\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Quartics over orders of prime-power index},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Quartics over orders of prime-power index}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a computable subring of the totally real
algebraic integers in which every computably enumerable set
has a finite-fold representation by a smooth quartic in three
or four variables.
Its fraction field can be prescribed, for instance as the
compositum of all real quadratic fields, and its intersection
with every finite subfield has index a power of eleven in
the ring of integers.
We enlarge the ambient fields by imposing congruences at
eleven, and separate the inputs by the splitting of cyclic
cubic fields at other primes.
A sieve and a theorem on quadratic integral points let us
introduce a finite set of points for each output.
The coefficients depend polynomially on the input, and each
equation has infinitely many rational points integral and smooth
simultaneously at any prescribed finite set of primes.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying few-variable equations and their
extensions and supplied earlier manuscripts. OpenAI's Codex
agents developed the mathematical arguments, wrote the text
and ran finite checks. The deductions here have not undergone
external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}
An order of index a power of a fixed prime agrees with the
ring of integers locally at all other primes. We ask whether
a single prime can account for the difference at every
finite layer of an infinite algebraic extension, while
solubility in a few variables remains undecidable.
Theorem~\ref{th:eleven139} answers this question for a
class of prescribed fields.

The general representation theorem of Davis, Putnam, Robinson
and Matiyasevich~\cite{DPR,Mat} does not impose our bounds
on variables and degree. Sun and Xie~\cite[Theorem~1.1]{SX}
give representations by four nonnegative integers or five
ordinary integers. Our rings contain algebraic integers of
unbounded degree. The question with three or four unrestricted
ordinary integers remains open here.

Shlapentokh~\cite{Sh103} studied undecidability in algebraic
extensions of totally real fields. Ganz~\cite[Theorem~5.2(3)]{Ganz103}
gives an algebraic field with decidable root set and a complete
problem for systems of quadratics in three variables. Here all
the variables range over one ring. We impose a finite number
of solutions per output, smoothness and a simultaneous local
condition on a single equation of degree four.

\paragraph{A specific case.}
Let \(F\) be the compositum of all real quadratic fields.
Membership is decidable by testing whether the normal closure
is totally real with elementary abelian Galois group of exponent
dividing two. There is a decidable order in each finite
subfield, compatible under intersection, whose union \(R_*\)
has fraction field \(F\). For a fixed arity \(r\ge3\) there
is a polynomial \(P\in\Z[J,E,X_1,\ldots,X_r]\), of degree
four in the last \(r\) variables, such that
\[
 W_j(e)\ne\varnothing
 \quad\Longleftrightarrow\quad
 \exists\,\mathbf x\in R_*^r\quad P(j,e,\mathbf x)=0 .
\]
For a program printing one value on acceptance the nonempty
solution sets are finite. Even adjoining all the integers
of any fixed totally real number field preserves the result
with a computable change of the polynomial. Inverting eleven
is excluded from the assertion.

\paragraph{Method.}
We use the simplest cubic fields of Shanks and the separation
theorem of Okazaki and Hoshi~\cite{Shanks118,Hoshi118}.
The hyperelliptic bound of B\'erczes, Evertse and
Gy\H{o}ry~\cite{BEG} serves two purposes. It lists the
finitely many labels that can currently have a point, and
it tests each trial extension at those labels. Richert's
sieve~\cite{Richert120} bounds the number of additional
ramified primes. Levin's theorem~\cite{Levin109} gives
termination of the search without an effective list of
exceptional quadratic fields. Two real estimates then
give the required arities while keeping individual solutions.

\begin{definition}\label{def:q121}
Fix a computable enumeration of programs. Let \(W_j(e)\)
denote the set of distinct nonnegative integers printed
by program \(j\) on input \(e\), with \(0\in\mathbb N\).
Work in a computable algebraic closure of \(\Q\).
For a number field \(E\), a finite set \(S\) of its
finite places and an algebraic extension \(K/E\), write
\(\mathcal O_{K,S}\) for the union of the rings of integers
of finite layers, with denominators allowed above \(S\).
Effective Northcott means that one can list all elements
up to any rational bound on absolute multiplicative height.
\end{definition}

For \(m\ge3000\) put
\begin{equation}\label{eq:q121}
\begin{aligned}
 B_i(m)&=m^2+i^2\quad(1\le i\le8),&
 B(m)&=3\prod_{i=1}^{8} B_i(m),\\
 f_m(X)&=X^3-mX^2-(m+3)X-1,&
 H_m(U)&=B(m) f_m(B(m)U).
\end{aligned}
\end{equation}
At the first entry use the fixed input
\begin{equation}\label{eq:first121}
           m=3001+147\big((j+e)^2+j\big)^2 .
\end{equation}
A partition by outputs means one nonempty finite set
of points for each distinct output, with no other
points. The sets are computable given the output for
the upper ring and for any indicated domain with
decidable membership.

With \(c=B(m)\) define
\begin{equation}\label{eq:plane121}
 P_m(T,Y)=Y^2+2c^2T^3Y+mc^3T^4+(m+3)c^2T^2+c .
\end{equation}

\section{The genus-two curve and the input labels}
We use Shanks' cyclic cubic fields \(K_m\), the splitting
fields of \(f_m\). The only possible rational roots
\(\pm1\) fail and
\(\operatorname{disc} f_m=D(m)^2\) with
\(D(m)=m^2+3m+9\). The three roots are real and
\(K_m\) has degree three. For \(m\ge3000\) the fields
are pairwise distinct by the classification of Okazaki
as proved by Hoshi~\cite{Shanks118,Hoshi118}.

The identity
\begin{equation}\label{eq:shift121}
 P_m(T,Y)=(Y+c^2T^3)^2-H_m(T^2)
\end{equation}
identifies our quartic with \(C_m\colon z^2=H_m(T^2)\)
by an automorphism of the affine plane over \(\Z\).
The sextic is separable, since \(f_m(0)=-1\) and \(f_m\)
is separable. Thus \(C_m\) is smooth and geometrically integral,
with smooth completion of genus two. At infinity the plane
quartic cuts out \(T^3(2c^2Y+mc^3T)=0\). The simple point
is smooth. In the chart \(Y=1\) with homogenising variable
\(h\), the equation at the other point starts with
\(h^2+2c^2T^3\), with remaining terms of order at least four.
The double tangent meets the branch with multiplicity three,
giving an ordinary cusp.

Fix a number field \(J\) and allow a finite set of denominator
places. The effective hyperelliptic bound of B\'erczes, Evertse
and Gy\H{o}ry~\cite[Theorem 2.2]{BEG} lists all such integral
points on \(C_m\) and on the mixed cubic \(z^2=H_m(U)\)
over \(J\). Here and below one can determine the points at
a zero of the right side by a direct root test.

Only finitely many quadratic extensions of \(J\) give an
integral point on \(C_m\) with \(T\notin J\).
Indeed the two points at infinity on its smooth completion
are rational over \(J\) because the leading coefficient is
\(c^4\). Affine integral points are integral relative to
this boundary after a fixed enlargement of the places.
This follows by extending the affine model and its identification
with the open of the completion away from finitely many places.
Levin~\cite[Theorem 5.5]{Levin109} puts all but finitely
many points of degree at most two in fibres over rational
values of maps to \(\mathbb P^1\) of degree at most two
defined over \(J\). Each such map differs from \(T\) by
a fractional linear transformation over \(J\). Indeed a
degree-two fibre has at least two sections and hence is
canonical by Riemann--Roch in genus two. The complete
canonical pencil has dimension one. A map of degree one
is impossible. This proves the finiteness assertion.
For the mixed cubic we require \(U\) to lie in the fixed
ground ring throughout.

\subsection{A finite list with eight factors}

\begin{lemma}\label{lem:list121}
Fix \(M\ge3000,H_0>0\) in \(\Z\), and consider labels
\(l=M+H_0 v^2\) with \(v\in\mathbb N\). Let \(\Sigma\) be a finite set of primes
containing all those dividing \(6\prod_{1\le i<j\le8}(j^2-i^2)\).
There is a computable finite list containing all labels
admitting a point on \(z^2=H_l(U)\) integral away from
\(\Sigma\) in a number field with the following restriction.
Outside \(\Sigma\) its ramified primes are among a set
of primes \(q>8\) congruent to \(-1\bmod4\) together
with at most seven arbitrary primes. Neither set has to
be known to compute a list containing the labels.
\end{lemma}
\begin{proof}
No prime of the first kind divides \(l^2+i^2\). Each of
the seven others outside \(\Sigma\) divides at most one
factor. For some \(i\) every prime outside \(\Sigma\)
dividing \(l^2+i^2\) is unramified, divides no other
factor and sees \(f_l(B(l)U)\equiv-1\). Its valuation
in that factor must be even, by the square equation.
Consequently
\[
       (M+H_0v^2)^2+i^2=d y^2,\qquad
       0<d\mid\prod_{p\in\Sigma}p,\qquad y\in\Z .
\]
The quartic in \(v\) has four distinct roots. Apply the
effective bound~\cite[Theorem 2.2]{BEG} to all \(i,d\).
The square in the label rule is essential to this argument
with just one surviving factor.
\end{proof}

\subsection{Separating the families of inputs}

An entry specifies a number field \(E\) and a finite set \(S\) of rational primes not containing eleven. At the
first entry take \(\Q,\varnothing\).

We need
separate sets of labels even when a base field contains
cyclic cubic fields. Put \(F=\Q(\zeta_3)\).

Write
\(\lambda=3\zeta_3\), so \(D(m)=(m-\lambda)(m-\bar\lambda)\).
For the \(i\)-th entry let \(N_i^*\) be the normal closure of
\(E_i F\) over \(\Q\). We choose positive integers \(M_i,H_i\)
and a prime \(p_i^*>5\) such that the labels
\begin{equation}\label{eq:family121q}
                      m=M_i+H_i u^2,\qquad u\in\mathbb N,
\end{equation}
have the following properties.
\begin{enumerate}
\item \(p_i^*\) is unramified in \(N_i^*\),
ramified in every \(K_m\) of family \(i\) in the range
\(m\ge3000\), and unramified in all the other families.
\item For each cyclic cubic subfield of \(N_i^*\) over
\(\Q\) there is a prime inert in that subfield and
split completely in every \(K_m\) in family \(i\).
\end{enumerate}
These conditions separate different families at the primes used below.

For the inductive choice keep the square classes
\[
     \delta_i=(\lambda-M_i)/H_i,\qquad
     \bar\delta_i=(\bar\lambda-M_i)/H_i
\]
jointly independent in \(F^\times/F^{\times2}\).
Given the earlier families, take \(p_i^*\) split in \(F\)
such that all the previous classes reduce to nonsquares
at a place above it. Chebotarev gives such primes in the
multiquadratic extension by simultaneous sign change.
One can apply it over \(F\) and keep only degree-one
primes. Avoid the preceding constants, their prime supports,
all earlier auxiliary primes of this construction and the
primes ramified in \(N_i^*\). Thus \(D(m)\) is a unit at
\(p_i^*\) for every earlier family, since its vanishing
would make one of those nonsquares a square.

For each cyclic cubic subfield of \(N_i^*\) choose a
different fresh prime greater than three inert in it.
Require \(m\equiv-3/2\) at these primes. This is a split
specialisation since \(f_{-3/2}(1)=0\) and \(D(-3/2)=27/4\)
is a unit there. At \(p_i^*\) require \(p_i^*\Vert D(m)\)
by prescribing a lift of one simple root modulo \((p_i^*)^2\).
At each earlier \(p_j^*\) require \(m\equiv0\), giving
a unit discriminant. Add \(m\equiv1\bmod3\). Let \(H_i\) be a common multiple
of these moduli. At another fresh prime \(v_i>5\) split
in \(F\), avoiding \(H_i\) and every earlier square-class
support, impose \(v_i\Vert D(M_i)\). Take \(M_i\ge3000\)
by the Chinese remainder theorem satisfying this additional
requirement and all the requirements on \(m\).
At the two places over \(v_i\) the new pair of square
classes has valuation vectors \((1,0),(0,1)\) in some
order. This proves the induction.
Finally \(p_i^*\Vert D(m)\) forces ramification.
Locally \(f_m(Z+\zeta_3)\) is Eisenstein when
\(m\equiv3\zeta_3\), since \(f_m(\zeta_3)=m-3\zeta_3\)
and \(f_{3\zeta_3}(Z)=(Z-\zeta_3)^3\).
Use the conjugates in the other case. Unit discriminant
elsewhere at the prescribed primes gives unramifiedness.
This proves both assertions.

Thus \(M_i\equiv1\bmod3,\ 3\mid H_i\).
All the auxiliary primes used in the construction of the
families are greater than three. To begin, use
\(M_0=3001,H_0=147,\ p_0^*=7\). Indeed
\[
              D(3001)=7\cdot37\cdot34807.
\]
The valuations of the two initial square classes at the
places over seven are \((-1,-2)\) and \((-2,-1)\), up to
ordering. This gives the required independence directly.

Suppose the selected label is \(m\) and we want to exclude
another label \(l\) belonging to entry \(i\). For each
such \(l\) we can effectively find arbitrarily large primes
\(q\) with
\begin{equation}\label{eq:prime121}
\begin{gathered}
 q\equiv-1\bmod12,\qquad B(m)\text{ a nonzero square modulo }q,\\
 f_m\text{ split with distinct roots},\qquad
 f_l\text{ irreducible modulo }q,\\
 \operatorname{Frob}_q|_{N_i^*}\text{ conjugate to complex conjugation}.
\end{gathered}
\end{equation}
Here and below avoid the finite set of ramified primes in
the indicated fields and the primes of the two discriminants.
In fact \(K_l\not\subset N_i^*K_m\). In different families
this follows from ramification at \(p_i^*\). In one family
the intersection \(N_i^*\cap K_lK_m\) is trivial. Otherwise
it contains a cyclic cubic which would both split and be
inert at its designated prime, since the two distinct
cyclic cubics generate an elementary abelian extension.
Adjoining \(\zeta_{12},\sqrt{B(m)}\) to \(N_i^* K_m\)
does not change the noncontainment by the power of two
degree. Choose an automorphism trivial on this enlarged
field but nontrivial on \(K_l\). Multiply it by complex
conjugation, which acts trivially on both cubic fields
and on the real square root. Chebotarev~\cite{Cheb51}
gives \eqref{eq:prime121}. In particular, over \(q\)
the residue degrees in the compositum of \(E_i\) with
any unramified multiquadratic field divide two.
For an extra prime with no label to exclude one can use
complex conjugation alone.

\begin{lemma}\label{lem:sieve121}
Let \(m\equiv1\bmod3\) be a label. Fix a finite nonempty
set of distinct primes \(q>8\) at each of which \(g_m\)
has a simple root and \(B(m)\) is a unit. Let \(Q=\prod q\).
For a fixed squarefree integer \(D>0\) coprime to \(Q\)
there are arbitrarily large positive \(t\), found by search,
such that
\begin{equation}\label{eq:almost121}
 D\mid t,\qquad g_m(t)=Qd,\quad
 d>0,\quad (d,Q)=1,\quad\Omega(d)\le7 .
\end{equation}
Here \(\Omega\) counts prime factors with multiplicity.
\end{lemma}
\begin{proof}
The polynomial \(g_m\) is irreducible of degree six.
Indeed \(K_m\) is unramified at three by the unit discriminant.
For every root \(\rho\) of \(f_m\), \(X^2-B(m)/\rho\)
is Eisenstein there, since \(3\Vert B(m)\) and \(\rho\)
is a unit. A root of \(g_m\) generates the cubic field
through its square and has degree two over that field.

At each \(q\) lift the simple root modulo \(q^2\) so that
the valuation is exactly one. Combine these lifts with
\(t_0\equiv0\bmod D\). The polynomial
\[
                G(v)=g_m(t_0+DQ^2v)/Q
\]
has integer coefficients, is irreducible over \(\Q\)
and has no fixed prime divisor. At primes dividing \(Q\)
it is a nonzero constant modulo the prime. At primes of
\(D\) the numerator is \(-1\) modulo the prime. Elsewhere
the argument can be made zero modulo the prime.
Richert's weighted sieve~\cite[(12.41)--(12.46)]{Richert120}
gives infinitely many positive \(v\) with at most \(6+1\)
prime factors in the value. The leading coefficient is
positive, and we need no uniform bound on the first success.
\end{proof}

\section{A smooth quartic surface with simultaneous local points}
\label{sec:quartic137}
The plane quartic \eqref{eq:plane121} has an obstruction
at \(3\) over \(\Z_3\) when \(m\equiv1\bmod3\). We retain
all its points over every subring of the totally real
algebraic integers while giving the surface a rational
curve for simultaneous local points.
Let \(m\ge3000\), \(m\equiv1\bmod3\), and put
\[
 \begin{aligned}
 c&=3\prod_{i=1}^8(m^2+i^2),&
 R(T)&=mc^3T^4+(m+3)c^2T^2+c,\\
 P(T,Y)&=Y^2+2c^2T^3Y+R(T).
 \end{aligned}
\]
Thus \(P\) is the polynomial in \eqref{eq:plane121}.
Introduce the rational parameters
\begin{equation}\label{eq:abc137quart}
 \begin{aligned}
 n&=4c^{10}+1,\qquad J=n^2+c,\qquad b=(J-2)/J,\\
 a&=cb(1+b)/2,\qquad t=c(1-b^2)/2,\qquad u=1-2t,\\
 k&=t^2+2at .
 \end{aligned}
\end{equation}
Use \(X\) as the new coordinate. With an integer
\(\lambda\ge J^{12}\) write
\begin{equation}\label{eq:F137quart}
 \begin{aligned}
 S&=1+T^2+Y^2,\qquad Z=X-S,\qquad A=X+a-u,\\
 B&=A^2+TA+\lambda T^2,\qquad
 F=kP+Z(B+k),\qquad \mathcal F=J^4F .
 \end{aligned}
\end{equation}
In particular
\[
   a=\frac{c(J-2)(J-1)}{J^2},\qquad
   t=\frac{2c(J-1)}{J^2}.
\]
Thus \(\mathcal F\) has coefficients in \(\Z[m,\lambda]\).

\begin{theorem}\label{th:quartic137}
For \(m\equiv5\bmod7\) take \(\lambda=7J^{12}\).
For all \(m\) in the range above there is also an effective
integer polynomial choice of \(\lambda\), agreeing with this
choice modulo \(7\) when \(m\equiv5\bmod7\). Then the following
hold.
\begin{enumerate}
\item The surface \(\mathcal F=0\) is smooth and geometrically
integral, of degree four in \(T,X,Y\), quadratic in \(Y\).
\item Over every unital subring of the ring of totally real
algebraic integers, forgetting \(X\) gives a bijection of
its points with the solutions of \(P(T,Y)=0\). The inverse
inserts \(X=1+T^2+Y^2\).
\item Given any finite set of rational primes, infinitely many
rational points of this surface are simultaneously integral
with nonvanishing gradient modulo all the specified primes.
\end{enumerate}
\end{theorem}

\subsection{The real estimate}
\begin{proof}[Proof of Theorem~\ref{th:quartic137}(ii)]
We prove that every real point belongs to one of the two regions
\begin{equation}\label{eq:regions137}
      |Z|\le 8kc^4
       \qquad\text{or}\qquad
         \frac{c}{2J}<Z+c<\frac{3c}{2J}.
\end{equation}
Both imply \(|Z(Z+c)|<1\), and neither contains \(Z=-c\).
Indeed \(J>c^{20}\), \(0<t<2c/J\), \(0<k<5c^2/J\),
\(a+t=c-c/J\), \(a>c/2\), and \(u>3/4\).
Thus at a totally real integral point the algebraic integer
\(Z(Z+c)\) has norm of absolute value below one in a number
field of definition. This forces \(Z=0\), which proves (ii)
since \(k>0\).

To check \eqref{eq:regions137}, first note that
\(|P|\le c^4 S^2\) by the displayed coefficients and
\(2|T^3Y|\le T^4+T^2Y^2\).
If \(X\ge S/2\) then \(A\ge X\) and
\(B+k\ge A^2/2\ge S^2/8\), which gives the first bound.
For the other half of the real locus put \(V=-Z=S-X\ge S/2\).
The plane section has the identity
\begin{equation}\label{eq:node137}
 F_0=F(0,X,Y)=(X-u)(A-t)^2-Y^2A^2 .
\end{equation}
For example \(k(c-2t)=2ta^2\), which gives its constant
term after translating \(X\) by \(u\). Expanding at \(T=0\)
gives
\[
 F=F_0-A^2T^2
   +T^2\big[-\lambda V+k((m+3)c^2-1+mc^3T^2+2c^2TY)\big]
   -VTA.
\]
The bracket is at most \(-\lambda V/2\), since the term
multiplied by \(k\) is bounded in absolute value by \(c^4 S\).
Completing the square in \(T\) therefore gives
\begin{equation}\label{eq:real137quart}
             0=F\le F_0-A^2T^2+VA^2/\lambda .
\end{equation}
If \(X\ge u\), then \(A\ge a>t\). The right hand side is
at most \(A^2(2t-(1-1/\lambda)V)<0\). Hence \(X<u\).
Here \(A=0\) is impossible by \eqref{eq:real137quart}.
We obtain
\[
   T^2+Y^2\le V/\lambda,\qquad
           (u-X)(A-t)^2\le VA^2/\lambda .
\]
Since \(u-X=V-T^2-Y^2-2t\ge V/2\), this gives
\(|A-t|\le2|A|/\sqrt\lambda\), hence
\(|A|\le2t\) and \(|A-t|\le4t/\sqrt\lambda\).
Also \(V\le 2(1-X)\le4c\). Consequently
\[
  Z+c=\frac{c}{J}+(A-t)-(T^2+Y^2),\qquad
  |A-t|+T^2+Y^2\le4t/\sqrt\lambda+4c/\lambda<c/(2J).
\]
This proves the second bound. The second region is necessary
for this real argument because of the isolated real node of
the section \eqref{eq:node137}.
\end{proof}

\subsection{A rational curve for simultaneous approximation}
\begin{proof}[Proof of Theorem~\ref{th:quartic137}(iii)]
The identity \eqref{eq:node137} gives rational points at \(T=0\)
by
\begin{equation}\label{eq:points137}
          X=q^2+u,\qquad Y=q\left(1-\frac{t}{q^2+a}\right).
\end{equation}
We specify a nonempty open set of parameters at each prime.

At \(p\nmid J\) with \(a-t\) a unit take \(q=0\).
The derivative in \(X\) of \(F_0\) is then \((a-t)^2\).
If \(a-t\) vanishes modulo \(p\), choose a unit \(q\)
with \(q^2+a\ne0\bmod p\). This is possible by avoiding
at most two roots when \(p>3\). At \(2,3\) we have
\(a\equiv t\equiv0\bmod p\) and use \(q=1\).
Now \(A,Y\) are units by \eqref{eq:points137}. At an odd
prime use the derivative \(-2YA^2\) in \(Y\). At two
the derivative in \(X\) reduces to \((A-t)^2\), a unit.

At \(p\mid J\) we have \(p\nmid2c\), and
\(4c(J-1)\equiv-4c\equiv (2n)^2\bmod p\) is a nonzero square.
Take \(q\in\Q_p\) with \(q^2=2t=4c(J-1)/J^2\) by
Hensel's lemma. Then \(X=1\) and
\[
 Y=q\,\frac{a+t}{a+2t},\qquad
 J(a+t)=c(J-1),\qquad
 J^2(a+2t)=c(J+2)(J-1).
\]
Thus \(Y\) and \(J^2 A\) are units, and
\(\mathcal F_Y=-2Y(J^2 A)^2\) is a unit too.
In all cases the formulae are defined on neighbourhoods of
the indicated parameters. Weak approximation in the rational
parameter gives infinitely many points satisfying all the
conditions simultaneously.

One may also choose these parameters by integer arithmetic
without factoring \(J\). Write \(q=\theta/J\) and impose
\[
 \theta\equiv 2n+Jv\pmod{J^2},\qquad nv\equiv c-1\pmod J.
\]
Then \(\theta^2\equiv4c(J-1)\bmod J^2\), so \(X\)
is integral. At each \(p\mid J\), the denominator in
\eqref{eq:points137} after replacing \(q^2\) by \(2t\)
has valuation \(-2v_p(J)\). The numerator \(q^2+a-t\)
has valuation \(-v_p(J)\). Adding the integral correction
\(q^2-2t\) to each preserves these valuations.
At the other specified primes on the branch \(q=0\) use
\(q\equiv0\bmod p^{1+v_p(a)}\) to preserve \(Y\equiv0\).
On the unit branch the chosen residue modulo \(p\) suffices.
Combine by the Chinese remainder theorem.
\end{proof}

\subsection{Smoothness and an explicit choice at the first entry}
\begin{proof}[Proof of Theorem~\ref{th:quartic137}(i)]
In \eqref{eq:node137} the two coefficients as a polynomial
in \(Y\) have no common factor in \(X\), since \(a,t\ne0\).
The rational function
\((X-u)(A-t)^2/A^2\) is not a square even over
\(\overline{\Q}(X)\). Thus this plane section is geometrically
integral. Since \(F\) is monic of degree three in \(X\),
any nontrivial factorisation would specialise to a nontrivial
one at \(T=0\). The term \(-X^2Y^2\) shows that the degree
is four.

At \(T=0\) the only possible singular point of the section
has \(Y=0,\ A=t\). There \(F_T=ZA=-t(a+t)\ne0\).
At \(T\ne0\) write
\[
 F=-B Y^2+2kc^2T^3Y+kR(T)+(X-1-T^2)(B+k).
\]
A singular point must have \(B\ne0\) and \(BY=kc^2T^3\).
On completing the square it therefore gives a singular point
of the plane equation
\[
 \Delta(T,X)=B\big[kR(T)+(X-1-T^2)(B+k)\big]+k^2c^4T^6=0 .
\]
This polynomial is monic of degree five in \(X\) and of
total degree at most six. Set \(D(T)=\operatorname{disc}_X\Delta\).
Its degree is at most \(28\). Indeed the discriminant has
ordinary degree at most eight and weighted degree twenty
when the coefficient of \(X^i\) has weight \(5-i\).
That coefficient has \(T\)-degree at most \(6-i\).

We record two elementary facts about this projection. First,
\(T^3\mid D(T)\). At \(T=0\) one has
\(\Delta=A^2(X-u)(A-t)^2\). Factor over
\(\overline{\Q}[[T]]\) into the two monic quadratics and
the monic linear factor reducing to the indicated relatively
prime powers. At \(A=0\) the value of \(\Delta\) is
\(O(T^2)\), so the quadratic lifting \(A^2\) has constant
term in the variable \(A\) divisible by \(T^2\). Its
discriminant is divisible by \(T^2\), and that of the other
quadratic by \(T\). Second, a singular point over \(T=T_0\)
forces a zero of \(D\) of order at least two. For a root
of multiplicity two the same quadratic argument applies,
because \(\Delta_T=0\) at the root. For multiplicity at
least three the Sylvester matrix of \(\Delta,\Delta_X\)
has corank at least two after specialisation, so its determinant
vanishes to order at least two.

For \(m\equiv5\bmod7\) and \(\lambda\equiv0\bmod7\),
the reductions of \(m,c,J,a,t,u,k\) are respectively
\(5,2,6,5,6,3,5\). In order of increasing degree the
coefficients of \(D(T)/T^3\) modulo \(7\) are
\[
 \begin{gathered}
 3,0,1,5,0,5,5,5,3,4,0,5,4,\\
 6,4,3,4,5,3,6,4,5,5,4,5,1 .
 \end{gathered}
\]
The discriminant of this degree \(25\) polynomial is
\(4\bmod7\). These two finite computations use only the
univariate discriminant, first in \(X\), then in \(T\).
Since the degree bound is attained in reduction, the
characteristic-zero polynomial is squarefree. Thus
\(\lambda=7J^{12}\) works directly for all inputs
\eqref{eq:first121}.

For completeness one can also choose \(\lambda\) polynomially
for the other entries, without the congruence on \(m\).
At \(Z=0\) the restriction to the smooth graph \(X=S\)
is \(kP(T,Y)\), so all its zeros are smooth by
\eqref{eq:shift121}. On \(TZ\ne0\) a singularity can occur
only at a critical value of
\[
           (T,X,Y)\longmapsto -F|_{\lambda=0}/(ZT^2).
\]
There are finitely many such values over an algebraically
closed field of characteristic zero. On each irreducible
component of the critical set the differential of the
function is zero, and therefore the function is constant
there, by separability in characteristic zero.

Here are details ensuring effectiveness and polynomial
dependence. With \(m,\lambda\) indeterminate the polynomials
\(F,F_X,F_Y,F_T,sZT-1\) have no common zero over an
algebraic closure of \(\Q(m,\lambda)\), by the preceding
critical-value argument over \(\overline{\Q(m)}\).
Compute a certificate of the unit ideal by polynomial
elimination and clear denominators, using \(J^4F\)
in place of \(F\). This produces a nonzero
\(C(m,\lambda)\in\Z[m,\lambda]\) vanishing at every bad
pair on this open set. Only finitely many integer values
of \(m\) make \(C(m,\cdot)\) identically zero. Find them
by the common roots of its coefficient polynomials.
For each such \(m\) in the required range repeat the same
calculation at fixed \(m\), obtaining a nonzero polynomial
in \(\lambda\). Let \(s(m)\) be the sum of the squares of
the coefficients in \(\lambda\) of all these certificates,
including the original one. The choice
\(\lambda=7(J^{12}+2+s(m))\) exceeds the Cauchy root bound
for the relevant nonzero certificate at each integer \(m\).
It retains the explicit reduction at seven.
\end{proof}

\section[Quartics with finite sets in every arity]{Adding variables to a smooth quartic without changing its integral points}
\label{sec:tower139}
To pass from three variables to four, we add a single
coordinate.
The new equation will put that coordinate at distance
less than one from an integral polynomial at every real point.
After taking a norm, the old equation is recovered exactly.
The input may be any smooth affine equation of degree at most four.

\begin{theorem}\label{th:tower139}
Fix \(n\ge1\). For each nonzero \(f\in\Z[x_1,\ldots,x_n]\)
of degree at most four with smooth affine zero locus over
\(\Q\), put
\begin{equation}\label{eq:tower139}
\begin{aligned}
 A&=1+\sum_{\alpha} f_\alpha^2,\qquad M=8A,\qquad
 S=1+\sum_{i=1}^n x_i^2,\\
 G_d(\mathbf x,w)&=f(\mathbf x)+(w-S)
                     \bigl(M(w^2+S)+d\bigr),
 \qquad f=\sum_\alpha f_\alpha\mathbf x^\alpha .
\end{aligned}
\end{equation}
There is an explicit positive integer \(d\), polynomial in
the coefficients of \(f\) with integer coefficients depending
only on \(n\), for which the following statements hold.
\begin{enumerate}
\item The affine hypersurface \(G_d=0\) is smooth and geometrically
integral of degree four. No nonzero translation over
\(\overline{\Q}\) preserves it.
\item Over every unital subring \(R\) of the totally real
algebraic integers, the map
\(\mathbf x\mapsto(\mathbf x,S(\mathbf x))\) identifies
the zeros of \(f\) in \(R^n\) bijectively with the zeros of
\(G_d\) in \(R^{n+1}\).
\item The same graph sends rational points integral and smooth
modulo every prime of a prescribed finite set to rational
points with the same properties.
\end{enumerate}
The parameter in the proof is a uniform bound. It is not
designed to minimise the size of the coefficients.
\end{theorem}

\subsection{The graph and the geometry}
\begin{proof}[Proof apart from the uniform parameter choice]
First take any integer \(d>MA\). At a real point,
\[
 |f(\mathbf x)|\le A S^2 ,
\]
since the absolute value of each monomial is at most \(S^2\)
and \(\sum |f_\alpha|\le A\). If \(w\le S/2\), the second
summand of \(G_d\) has absolute value at least \(MS^2/2\),
which is too large. At every real zero we therefore have
\begin{equation}\label{eq:distance139}
        |w-S|\le \frac{AS^2}{Mw^2}<\frac{4A}{M}=\frac12 .
\end{equation}
For a point over \(R\), take a number field containing its
coordinates. It is totally real if chosen to be generated by
them. The norm of \(w-S\) in that field is an integer of
absolute value less than one. Thus \(w=S\), and substitution
gives \(f=0\). This proves (ii). For (iii) the identity
\(G_d(\mathbf x,S(\mathbf x))=f(\mathbf x)\) gives the
claim by the chain rule, also after reduction.

Consider a factorisation over \(\mathbb C\). The polynomial
in \(w\) has degree three with constant leading coefficient
\(M\). A nontrivial factorisation would give a polynomial
root in \(\mathbb C[\mathbf x]\). There is then a real
polynomial root \(r\), since a nonreal root and its conjugate
leave a real third root by the sum of roots. By
\eqref{eq:distance139}, \(r-S\) is bounded on \(\mathbb R^n\),
so \(r=S+\delta\) for a real constant \(\delta\). Thus
\[
      f=-\delta\bigl(M((S+\delta)^2+S)+d\bigr).
\]
Since \(f\ne0\), the coefficient \(-M\delta\) of \(x_1^4\)
is a nonzero integer. Consequently
\(|f(\mathbf 0)|\ge d/M>A\), a contradiction.

Write \(S_2=\sum x_i^2\). The highest homogeneous part is
\[
 (G_d)_4=f_4-M S_2(w^2+S_2),
\]
where \(f_4=0\) is allowed. In particular the degree is four.
If a translation preserves the hypersurface, irreducibility
makes the translated polynomial a constant multiple of \(G_d\),
and the displayed part gives multiplier one. The degree-three
part of the difference is then the directional derivative of
\((G_d)_4\) along the translation vector. Its coefficient of
\(w^2\) forces all \(x_i\)-components of that vector to vanish,
and its coefficient of \(w\) forces the last component to vanish.

At \(w=S\) smoothness follows from the chain rule as in (iii).
On \(w\ne S\), a singular point would make \(d\) a critical
value of the regular function
\[
       -\frac{f}{w-S}-M(w^2+S).
\]
There are only finitely many such values over
\(\overline{\Q}\). Indeed the differential vanishes on each
irreducible component of the critical set, and a nonconstant
element of a function field in characteristic zero has
nonzero differential over the algebraically closed constant
field. It remains to choose \(d\) uniformly outside this
finite set of bad parameters.
\end{proof}

\subsection{An explicit integer polynomial for the parameter}
For an integer polynomial \(a\) write \(\|a\|_1\) for the sum
of the absolute values of its coefficients. Start with
\[
       b=n+2,\qquad D=4,\qquad H=40A(n+2)^2.
\]
Perform the following update \(n+1\) times, using the old values
on the right at each update:
\begin{equation}\label{eq:bounds139}
\begin{aligned}
 N&=(b+1)^2(D+1)^2,\\
 (b,D,H)&\longleftarrow
 \left(2^{b+1+2N},\ NbD^2,\ (NH^{bD})^N\right).
\end{aligned}
\end{equation}
One choice in Theorem~\ref{th:tower139} is
\begin{equation}\label{eq:parameter139}
                        d=2+MA+H
\end{equation}
using the final \(H\). Since \(b,D,N\) at each step depend only
on \(n\), this is an integer polynomial in the coefficients
of \(f\).

\begin{proof}[Proof of the bound]
Over \(\overline{\Q}\) the bad parameters are defined by the
existence of \((\mathbf x,w)\) satisfying \(G_d=0\) and the
vanishing of its \(n+1\) partial derivatives in these coordinates.
The initial \(b,D,H\) bound the number, total degree and
coefficient norm of these polynomials, counting \(d\) as a
variable. Indeed \(\|G_d\|_1\le A+(n+2)(M(n+2)+1)\),
and differentiation costs at most a factor of four.

We show that eliminating one existential variable from a
Boolean combination of zero tests on at most \(b\) polynomials
with these bounds gives a Boolean combination with the
updated bounds. Denote the variable by \(z\). Split into
at most \(2^b\) assignments of zero or nonzero to the
polynomials and keep those assignments satisfying the
Boolean formula. For one such assignment let \(h_1,\ldots,h_e\)
be the polynomials required to vanish and \(g\) the product
of those required to be nonzero, with empty product one.
For fixed values of the remaining variables the test becomes
\[
    \exists z\quad h_1(z)=\cdots=h_e(z)=0,\quad g(z)\ne0
       \quad\Longleftrightarrow\quad
          g^D\notin (h_1,\ldots,h_e)
                  \ \text{in }\overline{\Q}[z].
\]
For a nonzero ideal this follows by taking a greatest common
divisor, whose roots have multiplicity at most \(D\).
For the zero ideal it is just the test that \(g\) is not the
zero polynomial.

Membership is equivalent to \(g^D\) belonging to the linear
span of
\[
      z^j h_i,\qquad 0\le j\le bD+bD^2,\qquad 1\le i\le e .
\]
Indeed the successive two-polynomial B\'ezout identities
express the greatest common divisor with coefficient degrees
at most \(bD\), since each step adds at most \(D\).
Multiplication by the quotient of \(g^D\) by that divisor
adds at most \(bD^2\). This argument skips zero generators,
and the zero ideal is tested by the same span.

Form the coefficient matrix in \(z\) of the displayed
polynomials and compare its rank with the rank after adjoining
the column of \(g^D\). There are at most \(1+D+bD+bD^2\)
rows and \(1+b(1+bD+bD^2)\) columns, each at most \(N\).
Before specialisation each entry has degree at most \(bD^2\)
and norm at most \(H^{bD}\) in the remaining variables.
The two matrices together have at most \(2\cdot4^N\) minors.
Each has degree at most \(NbD^2\) and norm at most
\(N!H^{bDN}\le(NH^{bD})^N\). This proves
\eqref{eq:bounds139} and includes all degree drops under
specialisation.

After eliminating all \(n+1\) coordinates the tests concern
univariate integer polynomials in \(d\). Every root of a
nonzero one has absolute value at most \(1+H\), by the
elementary polynomial root bound. Outside this disk all the
tests have fixed truth values, including those on identically
zero polynomials. The bad set is finite by the preceding
critical-value argument, so it contains no point outside
the disk. Equation~\eqref{eq:parameter139} proves the claim.
\end{proof}

For a smaller choice on a one-parameter input one can instead
use the certificate procedure in the proof of
Theorem~\ref{th:quartic137}. On the open set \(w\ne S\)
adjoin \(v(w-S)-1\) to the singularity equations. Over the
field of rational functions in the label and \(d\), their
ideal is the unit ideal by the same critical-value argument.
Clearing a certificate gives a nonzero integer polynomial
in the label and \(d\). Repeat at each of the finitely many
integer labels for which this polynomial vanishes identically
in \(d\). Add to \(2+MA\) the sums of the squares of the
coefficients in \(d\) of the original and all the repeated
certificates after clearing denominators. At each label at
least one resulting polynomial in \(d\) is nonzero, and its
root bound is smaller than this choice.

\section[Orders of index a power of eleven]{A polynomial input rule for orders of index a power of eleven}
\label{sec:eleven139}

There is a way to fix the fraction field in advance, to use
only one prime in the indices and to keep polynomial dependence
on the program. We use a separation condition
for the cyclic cubic fields used in \eqref{eq:q121}. We give
a sufficient condition which admits fields of unbounded degree.

Let \(\Omega/\Q\) be a Galois extension with decidable membership
in a fixed computable algebraic closure. Assume that \(\Omega\)
contains all real quadratic fields and that no finite Galois
subextension has a Galois group with a composition factor
isomorphic to \(C_3\). Write \(\Omega^+\) for its totally real
part and \(\mathcal T\) for all totally real algebraic integers.
Examples include the compositum of all real quadratic fields
and the union of all finite Galois extensions of degree a power of two.
There is a largest field with these hypotheses. Take the
union of all finite Galois extensions with the indicated
restriction on composition factors. The class is closed under
quotients, normal subgroups and extensions. For a compositum,
the kernel of restriction to the first field is a normal
subgroup of the second Galois group, by restriction to the
second field. This proves closure under composita. To decide
membership test the normal closure of the candidate. This
largest field includes all finite Galois extensions of
degree prime to three, and also the extensions with groups
\(A_n,S_n\) for \(n\ge5\), by simplicity of \(A_n\).

For a finite set \(S\) of rational primes, write \(D[S^{-1}]\)
for the ring obtained from \(D\) by inverting the primes in \(S\).
For a number field \(E\) write \(N\) for its normal closure.
For rings in a common field, juxtaposition denotes the subring
they generate.

\begin{theorem}\label{th:eleven139}
For each such \(\Omega\) there is a computable totally real
multiquadratic extension \(L_*/\Q\) of infinite degree
and a decidable Galois-invariant unital ring
\[
       \mathcal O_{L_*}\subset R_*\subset\mathcal O_\Omega
\]
with the following properties.
\begin{enumerate}
\item For each number field \(J\subset\Omega\), \(R_*\cap J\)
is a computable order of index a power of \(11\).
These indices are unbounded even for real quadratic \(J\).
In particular
\[
 R_*[1/11]=\mathcal O_\Omega[1/11],\quad
 \operatorname{Frac}(R_*)=\Omega,\quad
 \operatorname{Frac}(R_*\cap\mathcal T)=\Omega^+ .
\]
\item For every number field \(E\) put
\[
 \mathcal B_N=\{x\in\mathcal O_{N\Omega}:
       ux\in\mathcal O_N R_*\ \text{for some integer }u
                                        \text{ prime to }11\}.
\]
Then \(\mathcal O_{NL_*}\subseteq\mathcal B_N\).
For any finite \(S\) with \(11\notin S\), the ring
\(\mathcal B_N[S^{-1}]\) has decidable membership and
effective Northcott, uniformly in \(E,S\).
\item For each \(E,S\) as in (ii) one can compute a polynomial
\(m(j,e)\in\Z[j,e]\) such that the smooth plane quartic
\eqref{eq:plane121} gives a partition by outputs of \(W_j(e)\)
over every common ring
\[
             \mathcal O_{L_*}\subseteq D
                   \subseteq\mathcal B_N[S^{-1}] .
\]
For \(E=\Q,\ S=\varnothing\), use exactly \eqref{eq:first121}.
\item For \(S=\varnothing\) and each fixed arity \(r\ge3\),
the same label gives a single smooth geometrically integral
affine quartic, with integer coefficients polynomial in
\(j,e\), over every common ring
\[
             \mathcal O_{L_*}\subseteq D
                        \subseteq\mathcal B_N\cap\mathcal T .
\]
Projection to the two original coordinates is bijective on
the \(D\)-points. Each input has infinitely many rational
points simultaneously integral and smooth modulo any
prescribed finite set of primes.
\end{enumerate}
In both representations the group attached to a given
output can be listed if \(D\) has decidable membership.
\end{theorem}
The auxiliary field \(L_*\) depends on the construction.
The finite set in the last sentence of (iv) may include \(11\).
Inverting \(11\) in the domain of the unknowns would be
a different operation.

\subsection{Keeping the old points when the ambient field grows}

For a finite layer \(K\) of \(\Omega\), always Galois over
\(\Q\), maintain an invariant order \(A\subseteq\mathcal O_K\)
of index a power of \(11\). For a full order \(C\) of a
number field \(J\), write
\[
  C^\dagger=\{x\in\mathcal O_J:ux\in C
                 \text{ for some }u\in\Z,\ 11\nmid u\}.
\]
It agrees with \(C\) at \(11\) and with the maximal order
at all other primes, as follows from the primary decomposition
of \(\mathcal O_J/C\). These are effective lattice operations.
Use \(C_N(A)=(\mathcal O_N A)^\dagger\) in \(NK\). The product
is a full order since its rational span contains both
fields and is a finite-dimensional domain. In particular
\(C_{\Q}(A)=A\).

At any stage finitely many entries \((E_i,S_i)\) are active,
including the initial one \((\Q,\varnothing)\). At activation
make sure \(K\) contains \(N_i\cap\Omega\), where \(N_i\)
is the normal closure of \(E_i\). This intersection is
computable by testing subfields of \(N_i\). For any larger
finite normal layer \(K'\), the degree formula
\[
          [N_iK':K']=[N_i:N_i\cap\Omega]=[N_iK:K]
\]
shows that \(N_iK\) and \(K'\) are linearly disjoint over
\(K\). All active entries will retain the intersection
\begin{equation}\label{eq:cap139}
        C_{N_i}(A')\cap N_iK=C_{N_i}(A)
\end{equation}
at an enlargement to \(A'\) in \(K'\), also after
localisation at the specified \(S_i\), by clearing denominators.

First suppose that \(K'\) is prescribed. Take
\(A'=A+11^t\mathcal O_{K'}\), increasing \(t\) as necessary.
At \(11\), \(C_{N_i}(A')\) is contained in the sum of
\(C_{N_i}(A)\) and \(11^t\mathcal O_{N_iK'}\) after
localising at \(11\). Choose \(11^t\) divisible by every
active index \([\mathcal O_{N_iK}:C_{N_i}(A)]\).
Intersecting the displayed sum with the old field at
\(11\) gives exactly the old order there. At the other
primes both orders are maximal. This proves
\eqref{eq:cap139}.

If \(x\in C_{N_i}(A')[S_i^{-1}]\) does not belong to
\(N_iK\), choose a relative automorphism \(\sigma\) moving
it. At every prime over \(11\) the difference \(x-\sigma x\)
is divisible by \(11^t\), since \(11\notin S_i\).
Consequently its absolute multiplicative height satisfies
\begin{equation}\label{eq:elevenheight139}
             11^t\le H((x-\sigma x)^{-1})\le 2H(x)^2 .
\end{equation}
We can exclude all new elements below a given height.

We can also exclude new points for \emph{all} labels of
each active entry, including the infinitely many inputs
whose programs have not run yet. Use the families
\eqref{eq:family121q} with their separating conditions,
taking \(N_i^*=N_i\Q(\zeta_3)\) there. Lemma~\ref{lem:list121}
applied with all ramification of \(N_iK'\), the primes
in \(S_i\) and its fixed bad primes in \(\Sigma\) leaves an
effective finite list for each family. Indeed put \(U=T^2\)
in that lemma and use \eqref{eq:shift121}. Over the full
\(S_i\)-integers of \(N_iK'\) the points at each listed
label are effectively listable by the hyperelliptic bound
\cite[Theorem~2.2]{BEG}. Make \(11^t\) larger than
twice the square of each coordinate height. Equations
\eqref{eq:cap139} and \eqref{eq:elevenheight139} exclude all
new points. This proves the prescribed enlargement step.

\subsection{Introducing points for one label only}

Use the family construction preceding \eqref{eq:prime121}.
Here we explain why its separation survives the new layers.
For distinct labels \(l,m\), with \(l\) in entry \(i\), it gives
\(K_l\not\subseteq N_i^* K_m\), with \(K_l,K_m\) the cyclic
cubic fields of \eqref{eq:q121}. In fact
\begin{equation}\label{eq:sep139}
                  K_l\not\subseteq K N_i^* K_m .
\end{equation}
Otherwise the group of \(K N_i^* K_m/N_i^* K_m\) would
have a quotient of order three. But it is isomorphic
to a normal subgroup of \({\rm Gal}(K/\Q)\), since
\(N_i^* K_m\) is Galois over \(\Q\). Its composition
factors exclude \(C_3\). The same noncontainment holds
after adjoining \(\zeta_{12},\sqrt{B(m)}\), by the degree.
As in \eqref{eq:prime121}, multiply a nontrivial action
on \(K_l\) fixing this enlarged field by complex
conjugation, and apply Chebotarev. This supplies
arbitrarily large primes \(q\equiv-1\bmod12\) at which
\(B(m)\) is a nonzero square, \(f_m\) splits simply,
\(f_l\) is irreducible and the residue degrees in
\(N_iK\) divide two. The distinction between a normal
subgroup and an arbitrary subgroup matters here.

Now select a new output for label \(m\). Include in
\(\Sigma\) the primes of \(11B(m)\), all active denominator
primes, the ramification of all active fields \(N_iK\)
and the fixed bad primes of Lemma~\ref{lem:list121}.
Compute its lists for all active families, retaining
only assigned labels and adding \(m\) if needed.
For each other retained \(l\) prescribe a distinct prime
\(q\notin\Sigma\) as just proved. Prescribe one further
arbitrarily large prime \(p\notin\Sigma\) of the same
kind without an excluded label, using complex conjugation
alone. At each prescribed prime \(g_m(t)=f_m(B(m)t^2)\)
has a simple root, since the three roots of \(f_m\)
have product one and at least one is a square.
Apply Lemma~\ref{lem:sieve121} with \(D=11\) to obtain
\[
  11\mid t,\qquad a=H_m(t^2)>0,\qquad
  K'=K(\sqrt a),\qquad A'=(A[\sqrt a])^\dagger .
\]
Every prescribed prime divides \(a\) exactly once. Also
\(11\nmid a\), since \(11\equiv3\bmod4,\ 11>8\),
and \(g_m(t)\equiv-1\bmod11\).
The field \(K'\) is inside \(\Omega\), and the step is
quadratic over every \(N_iK\) by ramification at \(p\).
For each active entry,
\[
         C_{N_i}(A')=(C_{N_i}(A)[\sqrt a])^\dagger .
\]
This follows by comparison at \(11\) and away from \(11\).
The free basis \(1,\sqrt a\) before saturation proves
\eqref{eq:cap139} at \(11\), and elsewhere it is automatic.

Outside \(\Sigma\) all newly ramified primes are among the
prescribed primes and at most seven others, counted using
\eqref{eq:almost121}. Thus no omitted label can have a point.
For the retained labels reject a trial if any point over
the full \(S_i\)-integers of \(N_iK'\) has \(T\notin N_iK\).
For each failure choose \(p\) larger, unramified in all
previously rejected fields, and repeat. The finite lists
remain fixed. These tests are effective. The genus-two
argument after \eqref{eq:shift121}, using
\cite[Theorem~5.5]{Levin109}, gives only finitely many
exceptional quadratic extensions of each old field at
each label. Ramification at the new prime makes the
extensions distinct, so the procedure stops.

At any other retained label \(l\), a new point must now
have \(T\in N_iK\) and generate the quadratic extension by
\(z=Y+B(l)^2T^3\). At the prescribed prime \(q\) for \(l\),
\(B(l)\) is a unit since \(q>8,\ q\equiv-1\bmod4\).
The residue degree in \(N_iK\) divides two, so \(f_l\)
has no root there. Thus \(H_l(T^2)\) is a unit there.
Its square root cannot generate the ramified extension,
a contradiction. At \(m\), both points
\[
                (T,Y)=(t,\ \pm\sqrt a-B(m)^2t^3)
\]
are new. In particular they already belong to the ring
generated by the square roots adjoined for outputs.

Finally, take \(p>16H_0^8\) at this step to exclude every
new element of height at most \(H_0\) over all active
old fields. In fact for any such new element \(x\) and
its conjugate \(x'\), \((x-x')^2\) is \(a\) times a
nonzero square of the old field. Its valuations over \(p\)
are odd. The sum of the weighted absolute logarithms at
these places is at least \(\log p\) since \(p\) is
unramified in the old field. The product formula gives
\(\log p\le2\log H((x-x')^2)\le8\log H(x)+4\log2\).

\subsection{The union and the polynomial rule}

\begin{proof}[Proof of Theorem~\ref{th:eleven139}]
Start with \(\Q,\Z\) and entry \((\Q,\varnothing)\).
Use the first family \eqref{eq:first121}, with no shift.
There is no point over \(\Z\) at any of these labels
because \(3\Vert B(m)\) and \(f_m(B(m)T^2)\equiv-1\bmod3\).
Enumerate all remaining entries \((E_i,S_i)\) with
\(11\notin S_i\). At stage \(s\ge1\), first perform the
prescribed enlargement with the next finite normal layer of
an exhaustion of \(\Omega\) and with \(N_i\cap\Omega\)
for the next entry, taking the compositum with the current
field. Activate that entry with
\[
         m=M_i+H_i\big(h_i+(j+e)^2+j\big)^2 .
\]
Use Lemma~\ref{lem:list121} with the current ramification
and denominators to take the integer \(h_i\ge0\) so large
that every label exceeds its finite list. Thus there are
no points even over the full current \(S_i\)-integers.
The assigned range and its inverse are computable by
integer square roots, and different families are disjoint
by their ramification conditions.

Dovetail all active computations and serve at most one
new distinct output per stage in a fair queue, using the
quadratic step. Use the height cutoff \(2^s\) in both
steps, also requiring \(t\ge s\) in the prescribed order
enlargement. All stages terminate by the arguments above.
Put \(R_*=\bigcup A\) and take \(L_*\) generated by the
successive square roots adjoined for outputs. There are infinitely many
services, with independent square classes by the fresh
ramified primes. The intersection of \(L_*\) with any
completed layer \(K\) is exactly the field generated by
the roots already admitted there. Indeed each later
service doubles the degree even over the intervening
ambient layer. This proves decidability of membership in
\(L_*\) by first finding a layer containing the candidate
after testing membership in \(\Omega\).

Equation \eqref{eq:cap139} for the initial entry proves
the order assertion by intersection with subfields.
If the indices on real quadratic fields were bounded by
\(11^b\), every real quadratic integer multiplied by
\(11^b\) would be in \(R_*\). To see unboundedness directly,
at each prescribed enlargement we also include
\(\sqrt q\) for a fresh prime \(q\ne11\) unramified in
the old \(K\). For \(11^a\sqrt q\) to enter
\(A+11^t\mathcal O_{K'}\), apply an automorphism over \(K\)
changing the sign of \(\sqrt q\). At \(11\) the difference
\(2\cdot11^a\sqrt q\) forces \(a\ge t\) if \(q\ne11\).
Later intersections are unchanged. This proves (i).

For each active \(N\), the union of \(C_N(A)\) equals
\(\mathcal B_N\), by the finite expression defining
membership. The ambient field \(N\Omega\) is decidable.
Indeed for a finite Galois \(J/\Q\) containing \(N\)
and a candidate, \(J\cap N\Omega=N(J\cap\Omega)\) by
Galois correspondence. Compute \(J\cap\Omega\) by testing
subfields. Now \eqref{eq:cap139} allows the membership
test in a finite layer including the candidate after
activation, also with the denominators in \(S\).
For a height bound, go beyond activation to a stage with
\(2^s\) larger than the bound. All required elements are
in that finite layer, by the two height estimates. In
degree at most \(d\) and height at most \(B\ge1\), integer
minimal polynomials have coefficients bounded by \(2^d B^d\),
so a finite root enumeration suffices.

For the inclusion of \(\mathcal O_{NL_*}\), use any finite
collection of square roots adjoined for outputs and extract a basis of the
radicands modulo squares in \(N\). The products of the
corresponding roots with exponents zero or one give a
relative basis. Its trace matrix is diagonal with entries
powers of two times products of radicands, all units over
\(11\). Thus the order they generate over \(\mathcal O_N\)
is maximal there. Saturation away from \(11\) gives the
whole ring of integers of this finite compositum in
\(\mathcal B_N\). This finishes (ii), including the
inclusion for \(N=\Q\).

In the upper ring, the points first entering at a service
are the difference of two effective finite lists. By
\eqref{eq:cap139} and the two exclusion arguments these
differences partition the solution set by outputs.
Restrict to \(D\). Both displayed points from each service
survive, proving (iii). For (iv) apply
Theorem~\ref{th:quartic137} and then
Theorem~\ref{th:tower139} successively. Use the polynomial
choice of the parameter in Theorem~\ref{th:quartic137}
for the general labels. The graph arguments apply to
every indicated ring and preserve the simultaneous
rational points.
\end{proof}

\begin{corollary}\label{cor:join139}
Put \(R_*^+=R_*\cap\mathcal T\). For any finite list of
totally real number fields \(E_1,\ldots,E_k\), the common
ring \(R_*^+\mathcal O_{E_1}\cdots\mathcal O_{E_k}\)
admits finite-fold representations by one smooth quartic
in each fixed arity at least three, with polynomial input
and the local conditions of Theorem~\ref{th:eleven139}.
The existence problem is computably enumerable complete
even with a promise of finitely many solutions.
\end{corollary}
\begin{proof}
Use the compositum of the given fields as \(E\). Its
normal closure is totally real. The indicated ring is
between \(\mathcal O_{L_*}\) and \(\mathcal B_N\cap\mathcal T\),
and is enumerable from the generators. Use a program
printing a single value upon acceptance and nothing else.
\end{proof}

One variable over \(R_*^+\) is decidable by testing
algebraic roots. Theorem~\ref{th:eleven139}(iii) gives
a complete problem in two. None of these assertions
descends to a fixed number field or to \(\Z\).

\begin{corollary}\label{cor:singleprime139}
The prime \(11\) throughout Theorem~\ref{th:eleven139}
can be replaced by any one prescribed prime
\(\ell>8\) with \(\ell\equiv3\bmod4\).
\end{corollary}
\begin{proof}
For all labels, \(\ell\nmid B(m)\). Include \(\ell\)
in \(\Sigma\), use \(D=\ell\) in Lemma~\ref{lem:sieve121}
and take the new real quadratic fields at primes different
from \(\ell\). Then \(a\equiv-B(m)\not\equiv0\bmod\ell\).
The only other requirements were that the prime be odd
for the trace determinant and absent from \(S\) for
\eqref{eq:elevenheight139}. The same proof applies.
\end{proof}

\begin{example}\label{ex:eleven139}
For \(m=3001\) use \(l=3148,4324\) as two test labels.
For the second we test the congruences alone, without
assigning it to an actual entry. The table displays local
data over \(\Q\), including the result of taking \(t=583436513\).
\[
\begin{array}{c|r|r|c|r|r}
 q&l&\sqrt{B(m)}&\text{roots of } f_m&t\bmod q&g_m(t)/q\bmod q\\ \hline
659&3148&37&4,493,527&89&99\\
1283&4324&461&289,292,1137&1244&480\\
1439&\text{none}&231&33,217,1312&1158&1083
\end{array}
\]
The two designated cubics \(f_l\) have no root at their
respective primes. Also \(11\mid t\) and \(a\equiv3\bmod11\).
These are test data for the prescribed local factors.
We do not assume that this particular \(t\) passes the
almost-prime sieve or the global tests for adjoining a root.
\end{example}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}